\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=26mm,vmargin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\ZZ}{\mathbb Z}

\newcommand{\LL}{\mathcal L}

\newcommand{\sm}{\mathrm{dist}_\infty}
\newcommand{\X}{\mathcal X}
\newcommand{\K}{\mathcal K}

\newcommand{\A}{\mathcal A}

\newcommand{\sgn}{\operatorname{sgn}}
\title{Finite certificates for the stability radius\\of inverse Stieltjes ratios}
\author{An Ju}
\date{January 3, 2027\\\small AI-generated research manuscript; independently AI-checked, not human peer-reviewed}
\begin{document}
\maketitle
\begin{abstract}
At successive levels of a positive Stieltjes transform, how far
can the ratios of inverse images and the level multipliers be
perturbed without losing admissibility? We approximate this
supremum-norm radius from length-$L$ words with uniform error
$O(1/L)$, even across vanishing ratios. A second radius,
measuring perturbations of the sampled values at fixed nodes,
has the same localization rate but is only $1/2$-H\"older in
the input, sharply even on periodic arrays.
The horizontal radius can be of quadratic order in this
vertical margin, but cannot be smaller in order. The proof uses a
compact pole cone, an exact mass balance at the end of a finite
chain, transport of both nodes and levels, and signed profiles
of total mass zero. We obtain effective inner finite-state
approximations and an error bound for the stability radius
of eventual interpolation by rounded mixtures.
\end{abstract}

\section{Two notions of robustness}
Let $1<b\le B<\infty$, $J=[b,B]$, $\A=J\times[0,1]$ and
$\X=\A^\ZZ$. Write $z=(\lambda,u)$ and set $Y_0=1$,
$Y_{i+1}=\lambda_iY_i$. For
\[
       H(s)=\sum_\ell \frac{m_\ell}{s+r_\ell},
       \qquad m_\ell>0,\quad r_\ell\ge0 ,
\]
take finite sums including a pole at zero. Let $H(S_i)=Y_i$
and record $u_i=S_{i+1}/S_i$. These ratios lie in
$(0,1/\lambda_i]$ since $sH(s)$ is nondecreasing.
As in \cite{UI}, let $\K$ be the product closure of the
resulting arrays, allowing all $\lambda$. This compact set
is shift invariant by rescaling the mass. Write $\LL_L$ for
its language of $L$ consecutive symbols ($L+1$ nodes).

Use the sup metric on arrays and words, including \emph{both}
coordinates, for all distances and interiors below. Put
\[
 r(z)=\sm(z,\X\setminus\K),\qquad
 r_L(z)=\inf_{j\in\ZZ}\sm(z_{[j,j+L)},\A^L\setminus\LL_L).
\]
We call $r$ the horizontal radius. It is at most one by
changing one ratio to one. For a word $w$ let $\gamma_L(w)$
measure how large a simultaneous box of \emph{relative level}
errors is attainable at the given ratios, with the convention
at zeros and cap given in Section~\ref{sec:cone}. Set
\[
 g_L(z)=\inf_{j\in\ZZ}\gamma_L(z_{[j,j+L)}),
 \qquad \gamma(z)=\inf_{L\ge1}g_L(z).
\]
This is the vertical margin. The two metrics of robustness
need not be numerically interchangeable.

\begin{theorem}\label{thm:main}
There are constants $c,C>0$ depending only on $b,B$ such that
for all arrays and all $L\ge1$,
\[
  0\le g_L-\gamma\le C/L,\qquad 0\le r_L-r\le C/L,
  \qquad c\gamma^2\le r\le C\gamma .
\]
In particular one strictly positive finite-length certificate
$g_L>C/L$ suffices for sup interior, and every interior
point passes such a test. The functions $\gamma_L$, uniformly
in length, and $\gamma$ are $1/2$-H\"older in the sup metric.
In general the exponent cannot be increased even for $\gamma$
on arrays of period eight with a common multiplier sequence.
The quadratic lower bound for $r$ in terms of $\gamma$ also
has optimal exponent, already on periodic arrays.
For real algebraic $b,B$ the constants can be made effective
and the individual word tests are semialgebraic.
\end{theorem}

In contrast, even testing \emph{all} words of one fixed length
for exact membership in the language does not characterize
$\K$ at constant base \cite[Section 5]{WS}. There is also a
distinction between bounded word length and a bounded number
of queries to a given input: a forbidden word may be very far
away. Section~\ref{sec:alg} explains the algorithmic conclusions.

\paragraph{Relation to previous work.}
The geometry of moment cones and finite atomic representation
is classical; see \cite{DS}. For a reconstruction problem
and optimality certificates from approximate Stieltjes values
in the upper half-plane see \cite{Gr}. Here the data are
moving ratios on an unbounded chain, and the estimates must
remain uniform as the number of nodes increases and relative
scales collapse. The qualitative powered-window theorem and
finite-state approximations of \cite{UI} do not give these
rates. The shell estimates of \cite{WS} concern repair, not a
lower bound for a full ball about the \emph{unchanged} input.
We refine both methods. We make no priority claim.

\section{Compactification and dual tests}\label{sec:cone}
On a word indexed from $0$ to $L-1$, normalize $Y_0=1$.
Define $C(u)\subset\mathbb R^{L+1}$ as the convex cone
generated by the following directions:
\begin{equation}\label{eq:row}
\begin{gathered}
 0\le q_i\le1,\quad h_L=1,\quad
 h_i=(1-q_i+u_iq_i)h_{i+1},\\
 q_{i+1}(1-q_i)=u_i q_i(1-q_{i+1})
                    \qquad(0\le i<L).
\end{gathered}
\end{equation}
Here $q$ has $L+1$ coordinates. If all ratios are positive,
set $S_0=1$, $S_{i+1}=u_i S_i$. These are just
\[
 q_i=S_i/(S_i+y),\qquad h_i=(S_L+y)/(S_i+y),
                         \quad 0\le y\le\infty ,
\]
with the limiting convention at infinity. The normalization
$h_L=1$ makes the cone closed: its section there is the convex
hull of a compact set, using at most $L+1$ directions by
Carath\'eodory. A bound on the last coordinate bounds every
coordinate and the total coefficient mass.

\begin{lemma}\label{lem:cone}
For any positive approximations $u'\to u$ the directions
in \eqref{eq:row} converge in Hausdorff distance to those at
$u$. A word lies in $\LL_L$ exactly when $Y\in C(u)$.
\end{lemma}
\begin{proof}
The graph is closed and bounded. Conversely suppose first
that $0<q_j<1$. Use $y'=S'_j(1-q_j)/q_j$. To the right,
$q_{i+1}$ is uniquely determined whenever $q_i<1$, and
remains $<1$; to the left $q_i$ is uniquely determined
whenever $q_{i+1}>0$, and remains positive. Thus every
subsequential limit gives the required row. A binary row is
all zeros, all ones, or ones followed by zeros at a cut
$u_i=0$. In the last case use $y'=\sqrt{S'_i S'_{i+1}}$;
the two constant cases use infinity and zero, respectively.
Compactness now gives Hausdorff convergence.

Necessity follows by taking limits of conical combinations
with bounded last coordinate. Conversely approximate the
given combination on positive scales as above, replacing
constants by distant poles and adding a tiny pole at zero.
At the prescribed nodes the resulting transforms have samples
converging to $Y$. The ratios of the \emph{actual} roots
at levels $Y_i$ converge to $u_i$: by
\cite[Lemma 2.1]{RS}, on each pair the ratio error is at most
the sum of absolute sample errors divided by the smaller of
the prescribed and observed level differences. Both differences
are eventually bounded away from zero. Extending the multipliers
arbitrarily gives the required bilateral approximants.
\end{proof}

Take
\[
     t_0=\frac{b-1}{4(b+1)},\qquad b_0=b\frac{1-t_0}{1+t_0}>1.
\]
Let $\gamma_L$ be the largest $t\in[0,t_0]$ such that
$Y(1+e)\in C(u)$ for every $\|e\|_\infty\le t$
(coordinatewise operations); put it equal to zero if
$Y\notin C(u)$. For the dual cone $C(u)^*$ we have
\begin{equation}\label{eq:corner}
 \gamma_L=\min\left(t_0,
 \left[\inf_{0\ne a\in C(u)^*}
 \frac{a\cdot Y}{\sum_i|a_i|Y_i}\right]_+\right).
\end{equation}
Indeed separation tests each linear functional on its worst
corner $e_i=-t\sgn(a_i)$. In particular, if for each dual
vector that corner has a fit within $dY_i$ in each coordinate,
the margin is at least $t-d$ for $0\le t\le t_0$.
For positive ratios dual feasibility asks for
$\sum_i a_i/(S_i+y)\ge0$ on $y\ge0$, including the limiting
sign of $\sum_i a_i$ at infinity; clearing denominators gives
a univariate test. At zeros use \eqref{eq:row}. Thus membership,
the margin and the distance to the forbidden words are
semialgebraic by real quantifier elimination \cite{Ba}.
For the distance use the infimum, not necessarily a minimum.

The margin cannot decrease on restriction to a subword:
each generator restricts to a multiple of a generator, or
zero if its restricted last coordinate vanishes. A common
rescaling of all levels does not affect the test. Also each
superlevel at positive height is closed by compactness of the
bounded representations. Finally every $Z\in C(u)$ satisfies
$Z_i\ge u_i Z_{i+1}$. Hence a positive margin $m$ implies
\begin{equation}\label{eq:reserve}
                \lambda_i u_i\le(1-m)/(1+m)
\end{equation}
by choosing opposite errors at two consecutive nodes.

\section{The finite chain and its terminal mass}
\begin{proposition}\label{prop:end}
For all $L$, $0\le g_L-\gamma\le A/L$ with
$A=20(1+t_0)b_0/(b_0-1)$.
\end{proposition}
\begin{proof}
Suppose $t=g_L>0$. Fix a finite interval of nodes $I$.
Pad on either side by $L$ nodes and translate to $[0,n]$,
so that $I=[L,n-L]$. For any $\|e\|_\infty\le t$ on this
padded interval write $Z_i=Y_i(1+e_i)$. Each $L$-window fits
$Z$ exactly in its cone. Thus $u_i\le Z_i/Z_{i+1}\le b_0^{-1}$.

Replace the zero ratios by a common small positive number,
retaining $u'_i\le Z_i/Z_{i+1}$. Form positive nodes $S_i$
from $u'$. Put $M_i=Z_i S_i$ and $K_i(y)=S_i/(S_i+y)$.
Then $M$ is nonincreasing. For any $0<\theta<1/4$ the
replacement can be made so small that for every start
$j=0,\ldots,n-L$ a finite positive measure $\mu_j$ satisfies
\[
  \left|\int K_i\,d\mu_j-M_i\right|\le\theta M_i
                         \quad(j\le i\le j+L).
\]
Indeed Lemma~\ref{lem:cone} approximates finitely many given
representations simultaneously, after rescaling each to its
own first node and then back, using remote poles for constants.

Write $k=j+L$. Extract the shell $(K_j-K_k)\mu_j$,
scale its mass down proportionally to $M_j-M_k$ if too large
or add the shortfall at $S_j$ otherwise, then clip locations
above $S_j$ to $S_j$. The resulting $\nu_j$ obeys
\begin{align}
 P_j(i)&=M_{\max(i,j)}-M_{\max(i,k)},\nonumber\\
 M_i^{-1}\left|\int K_i\,d\nu_j-P_j(i)\right|
 &\le15\theta\mathbf1_{\{j\le i<k\}}
       +5\left(b_0^{-|i-j|}+b_0^{-|i-k|}\right).
                                                    \label{eq:shell}
\end{align}
This is the mass-shell inequality \cite[Lemma 3.1]{WS}
in the variable-level version of \cite[Lemma 4.1, proof]{UI}.
For clarity, only $Z_h/Z_l,S_l/S_h\le b_0^{h-l}$ for $h\le l$
and monotonicity of $M$ are needed. Inside the shell the raw
discrepancy of kernels is $(1-K_i)K_k-K_i(1-K_j)$, with
terms bounded by $(S_k/S_i)K_i$ and $(S_i/S_j)K_j$.
The mass error is at most $2\theta M_j$. On shrinking a
raw mass $d$, use $M_j\le d+M_i$ and raw response at most
$\min(d,(1+\theta)M_i)$; filling and clipping together cost
at most $(2\theta+1)M_jS_i/S_j$ for $i\ge j$.
For $i\ge k$ use $K_i(1-K_k)\le(S_i/S_k)K_k$ instead,
and for $i<j$ use final mass and support for a deficit at
most $M_j S_j/S_i$. These give \eqref{eq:shell} also when
some mass differences vanish.

The terminal mass cannot in general be discarded. For $i\in I$
the two shifted sums telescope to
\begin{equation}\label{eq:terminal}
   \sum_{j=0}^{n-L}P_j(i)+
             \sum_{h=n-L+1}^n M_h=L M_i .
\end{equation}
Indeed the first $L$ uncancelled left terms are all $M_i$.
Add the second sum as an atom at zero to $\sum_j\nu_j$ and
divide by $L$. Since $K_i(0)=1$, summing \eqref{eq:shell}
gives relative error at most $15\theta+20b_0/((b_0-1)L)$.
Dividing the samples by $S_i$ gives a vector in the cone for
the modified ratios on $I$. Let $\theta$ and the replacements
tend to zero. The samples on $I$ are bounded, so closedness
of the bounded cone graph supplies a fit in the original cone
within $(A/L)Y_i$ of $Z_i$. Choosing the worst perturbation
separately for each dual vector on $I$ and extending it by
zero proves the claim by \eqref{eq:corner}.
\end{proof}

\section{A uniform modulus under joint transport}
\begin{proposition}\label{prop:shear}
For two words of the same length at distance $\delta$,
the vertical margins differ by at most $H_0\sqrt\delta$,
with an effective $H_0=H_0(b,B)$ independent of length.
The same holds for $\gamma$.
\end{proposition}
\begin{proof}
First take positive ratios. It suffices to transfer a positive
margin $m$ from the first word to the second. Assume
$0<\delta\le1/(4B)$ and $m\ge\sqrt\delta$, since otherwise
the one-sided bound follows by enlarging $H_0$. Fix any
relative perturbation $e$ of size at most $m$. Start with a
finite representation of the perturbed levels of the first
word. A constant term is allowed.

Change one symbol at a time, from right to left. Throughout,
compare to the levels formed from the current multipliers,
times the \emph{same} $1+e_i$. At cut $k$ normalize the current
node to one; the next node changes from $u$ to $v$, the
multiplier by a factor $\alpha$, with $|\alpha-1|\le\delta$.
All later nodes are multiplied by $v/u$. Set
\[
 D=\begin{cases}1&u\ge1/(2B),\\ \sqrt\delta&u<1/(2B),\end{cases}
 \quad a=\delta/D,\quad
 c_y=1+\frac{v-u}{\max(u,Dy)},\qquad
 f_y=1+(\alpha-1)\frac{u}{u+y}.
\]
Replace a pole of mass $M$ and location $y$ by mass $Mc_yf_y$
at $c_y y$, leaving constants unchanged. Both factors are
positive. Undo the normalization after the operation. The
following bounds in normalized coordinates compare transforms
before and after the cut:
\begin{equation}\label{eq:shear}
\begin{aligned}
 |H_{\rm new}(t)-H(t)|&\le3aH(u)/t&& (t\ge1),\\
 |H_{\rm new}(vt/u)-\alpha H(t)|&\le20BaH(u)&& (0<t\le u).
\end{aligned}
\end{equation}
For the first line use $|c_y-1|\le2a/(u+y)$,
$u c_y\le\max(u,v)\le1$ and subtract the fractions.
For the second line the new contribution is $Mf_y/(x+y)$,
$x=vt/(u c_y)$. Replacing $f_y$ by $\alpha$ at the old
argument costs at most $\delta M/(u+y)$. It remains to bound
the kernel change times $f_y\le2$. If $Dy\le u$ there is
no change. Otherwise $y\ge u$. For $D=1$, $c_y\ge1/2$
and $|x-t|\le4B\delta t$. For $D=\sqrt\delta$, both
$x,t\le Dy$ since $v\le c_yDy$. These imply the stated
bounds, also valid for constants.

Write $E$ for the maximum relative error over all nodes and
all stages. At a cut the contribution to the change in
\emph{signed relative error} is bounded by \eqref{eq:shear}
divided by the new perturbed target. There is no accumulated
rescaling of the old error, since the later targets change by
exactly $\alpha$. Using $H(u)$ at most $1+E$ times its old
target, each increment at $i$ is at most
\begin{equation}\label{eq:weight}
 100B^2(1+E)a_k
 \begin{cases}
    \displaystyle\prod_{j=i}^{k-1}\lambda_j u_j,&i\le k,\\
    b^{k+1-i},&i>k .
 \end{cases}
\end{equation}
Indeed all symbols strictly to the left of $k$ are still
original, so the factor $1/t$ there is the product of their
ratios from $i$ to $k-1$. On the right use growth by at least
$b$ per step for the nominal levels. Perturbation factors cost
at most $(1+t_0)/(1-t_0)$ and $\alpha^{-1}\le 2$.

For fixed $i$, sum the first case over cuts with $D=1$
using \eqref{eq:reserve}: their cost before the common factor
is at most $\delta/(1-(1-m)/(1+m))\le\sqrt\delta$.
For cuts with $D=\sqrt\delta$, each such index contributes
a factor $\lambda_k u_k<1/2$ to the products for all subsequent
indices in increasing order. Their cost is at most
$2\sqrt\delta$. The second case costs at most
$\sqrt\delta\, b/(b-1)$. Thus $E\le K_0\sqrt\delta(1+E)$
with $K_0=100B^2(3+b/(b-1))$. When $K_0\sqrt\delta\le1/2$
this gives $E\le2K_0\sqrt\delta$. Equation~\eqref{eq:corner}
now gives the desired one-sided estimate with $H_0=4K_0$;
the other parameter ranges are trivial for this choice.

To allow zeros, approximate both words by positive ones.
For fixed length the margins converge: closed positive
superlevels give the upper bound; for a positive margin
approximate all finitely many corner representations by
Lemma~\ref{lem:cone}, and use \eqref{eq:corner} for the lower
bound. This argument also allows converging multipliers.
Interchange the words and then take infima to finish.
\end{proof}

\section{Linear margin from a small power}
Let $P_p(\lambda,u)=(\lambda,u^p)$, coordinatewise.
We need more than strict feasibility of the compressed words.

\begin{proposition}\label{prop:power}
For $1<p\le2$ and every $w\in\LL_L$,
$\gamma_L(P_p w)\ge c_0(p-1)$, where $0<c_0\le t_0$
depends only on $b,B$ and is effective for real algebraic endpoints.
\end{proposition}
\begin{proof}
We give a finite version of the localized right inverse of
\cite[Section 3]{UI}. The change that matters is cancellation
in the profiles. It prevents a geometric sum from diverging
as $p$ decreases to one.

\paragraph{Signed profiles.}
For either $(c,d)=(1,\sqrt b)$ or $(1/\sqrt b,1)$ and
$\eta>0$, there is a bounded signed function $f$ supported
in $[1,2]$, of integral zero, such that
\begin{equation}\label{eq:profile}
 \left|\int_1^2\frac{f(t)}{x+t}\,dt-\mathbf1_{\{x\le c\}}\right|
 \le\frac{\eta}{(1+x)^2}\qquad(x\in[0,c]\cup[d,\infty)).
\end{equation}
Indeed set $z=1/(1+x)$ and approximate the continuous extension
across the gap of $z^{-2}\mathbf1_{\{x\le c\}}$ by polynomials
on $[0,1]$, taking value zero near $z=0$. After weighting by
$(1+x)^2$, differences of order $l\ge1$ give
\[
 \frac{(1+x)^2}{l! h^l}
 \sum_{k=0}^l\frac{(-1)^k\binom lk}{x+1+kh}
    =\frac{z^{l-1}}{\prod_{k=0}^l(1+khz)}\longrightarrow z^{l-1}
\]
uniformly as $h\downarrow0$. The identity follows by partial
fractions. These atomic combinations have total mass zero.
Spread each atom a sufficiently small distance to the right
inside $[1,2]$ using a uniform interval density; the derivative
of the weighted kernel in $t$ has modulus at most one.
For algebraic endpoints and rational $\eta$, search for
rational zero-sum atomic data with locations in $[1,2)$ and
strict error below $\eta/2$ in the weighted norm (the preceding
argument gives slack). A non-strict rational bound smaller
than $\eta/2$ can be tested by real quantifier elimination.
Then choose a rational spreading width using total variation.
Thus a common sup bound $F_0\ge1$ on the two profiles is effective.

\paragraph{Columns.}
First take a bilateral finite-pole model for the original word.
Use $S_i$ now for its nodes raised to $p$; thus
$\lambda_i S_{i+1}/S_i\le1$. Put $a=1/p$. By the fractional
Stieltjes formula \cite[Section 2]{UI},
\[
 H(s^a)=\int_0^\infty\frac{m(r)}{s+r}\,dr,\quad
 m(r)=\sum_y M_y m_y(r),\quad
 m_y(r)=\frac{\sin(\pi a)}{\pi}
           \frac{r^a}{r^{2a}+2yr^a\cos(\pi a)+y^2},
\]
for original masses $M_y$ at $y$. In particular $H(S_i^a)=Y_i$.
Use indices $0\le i\le L$, with the original predecessor
at $-1$ for the first jump. Set
\[
 U=S_i^a,\; V=S_{i-1}^a,\quad
 \Delta_y=(U+y)^{-1}-(V+y)^{-1},\quad
 l_y=\min(V,\max(U,y))^{1/a},\; D_i=Y_i-Y_{i-1}.
\]
On $l_y\le r\le2l_y$ we have
$m_y(r)\ge\sin(\pi a)\Delta_y/(9\pi)$
by \cite[Lemma 3.1]{UI}: for $X=r^a$ compare $X/(X+y)^2$
to $\Delta_y$, splitting at $y=V$.
Choose the first profile if $l_y^2\le S_i S_{i-1}$ and the
second otherwise. Then $x=S_j/l_y$ is on the small side
of its gap for $j\ge i$, on the large side otherwise.
Define the signed density
\[
 f_i(r)=\frac{Y_i}{D_i}\sum_y M_y\Delta_y f_{i,y}(r/l_y),
\]
where $f_{i,y}$ denotes that choice. Since
$\sum_y M_y\Delta_y=D_i$, the support of $f_i$ lies in
$[S_i,2S_{i-1}]$ and
\[
 |f_i(r)|\le \frac{9\pi F_0 b}{(b-1)\sin(\pi a)}m(r).
\]
The supports have multiplicity at most any integer $N\ge2$
with $b^{N-1}>2$: intersecting supports at $i<k$ require
$S_i\le2S_{k-1}\le 2b^{i+1-k}S_i$.

\paragraph{Uniform inversion.}
Let $T_{ji}=Y_j^{-1}\int f_i(r)/(S_j+r)\,dr$ for
$0\le i,j\le L$. Compare to
$A_{ji}=(Y_i/Y_j)\mathbf1_{\{i\le j\}}$.
Changing variables $r=l_y t$ in each summand and using
\eqref{eq:profile} gives
\[
 |T_{ji}-A_{ji}|\le
 \begin{cases}
   \eta b^{i-j},&j\ge i,\\
   \eta(Y_i/Y_j)(S_{i-1}/S_j)^2
              \le\eta B b^{j-i+1},&j<i .
 \end{cases}
\]
In the second line one copy of the node quotient cancels
all multipliers except the last; the other gives geometric
decay even without strict reserve. In max row sum norm,
$\|T-A\|\le\eta(1+B)b/(b-1)$, while
$\|A^{-1}\|\le1+1/b$ by first differences, using the identity
in row zero. Fix rational $\eta$ making the product of these
bounds less than $1/2$. Hence $\|T^{-1}\|\le2(1+1/b)$.
For any relative errors $e$ use the density
\[
                 m+\sum_{i=0}^L (T^{-1}e)_i f_i .
\]
It gives the required perturbed samples and is nonnegative
if $\|e\|_\infty\le c_0(p-1)$ for $c_0$ sufficiently small:
$\sin(\pi/p)\ge2(1-1/p)\ge p-1$. For instance take
\[
 c_0=\min\left(t_0,\frac{b-1}{144N F_0 b(1+1/b)}\right).
\]
The sample vector belongs to the cone by integrating the
normalized directions against the density divided by $S_L+r$.
Finally pass to the closure of the original models by closed
positive superlevels.
\end{proof}

\section{Horizontal distances and finite-state computation}\label{sec:alg}
\begin{proof}[Proof of Theorem~\ref{thm:main}, except sharpness]
Clearly $r\le r_L$: insert any forbidden word, keeping other
symbols fixed. For any $0<s<r_L$ apply $P_{1/(1+s)}$ to each
length-$L$ word. This changes it by at most $s$ since
$0\le t-t^{1+s}\le s$ on $[0,1]$ (differentiate in the
exponent). Each such decompressed word is therefore allowed.
By Proposition~\ref{prop:power}, $g_L\ge c_0r_L$, also when
$r_L=0$. Hence $\gamma\ge c_0r$ by taking the infimum.
Outside $\K$ there is a forbidden finite word by product
closedness and shift invariance, so $\gamma=0$ there.
Proposition~\ref{prop:shear} gives $\gamma\le H_0\sqrt r$.

For any $z'$ within distance strictly less than
$r_L(z)-A/(c_0L)$ of $z$, the distance function $r_L$ being
$1$-Lipschitz gives $r_L(z')>A/(c_0 L)$. Thus
$\gamma(z')\ge c_0 r_L(z')-A/L>0$, whence $z'\in\K$.
This proves the horizontal bound including the trivial case
of a nonpositive proposed lower radius. The other assertions
apart from sharpness follow from Sections 2--5.
\end{proof}

\begin{corollary}[Uniform inner discretization]\label{cor:grid}
For $0<s\le1$ and
\[
       L\ge4A/(c_0s),\qquad
       0<\delta\le(c_0 s/(4H_0))^2 ,
\]
any array each of whose $L$-words is within $\delta$ of
$P_{1+s}\LL_L$ satisfies $\gamma\ge c_0s/2$.
For real algebraic endpoints and rational $s$ one can construct
a finite-alphabet shift of finite type inside this region at
sup Hausdorff distance at most $s+\delta$ from $\K$, taking
a rational $\delta$ of order $s^2$.
\end{corollary}
\begin{proof}
Combine Propositions~\ref{prop:power}, \ref{prop:shear}
and \ref{prop:end}. On an algebraic $\delta$-net of the
alphabet, allow exactly the indicated length-$L$ words.
These tests are effective since the power has rational
exponent. Powering and rounding each symbol of any admissible
array to the grid gives a point of this finite-state model
within $s+\delta$. All output points belong to $\K$.
\end{proof}

Thus a continuous coordinatewise repair \emph{at chosen accuracy}
also follows without rounding: if all $L$-words are within
$\delta/2$ of $\LL_L$, simply apply $P_{1+s}$, which is
$2$-Lipschitz. This is not a retraction. The estimates require
only $O(1/s)$ memory length and $O(s^{-4})$ grid letters
for the joint alphabet, not polynomially many states.

\paragraph{Two-sided error bars.}
Throughout the rest of this section assume real algebraic $b,B$.
For algebraic periodic input, both $r$ and $\sm(z,\K)$ are
computable to any requested tolerance. The former uses the
minimum over one period of the word distances and the theorem.
For the latter, use the inner grid shift above. Its distance
from $z$ overestimates the true distance by at most $s+\delta$.
For a candidate tolerance synchronize its finite overlap graph
with the input phase and keep only symbols within tolerance.
A bilateral fit exists exactly when the graph contains a cycle:
a cycle can be repeated and phased, and any infinite path
repeats a vertex. One may test just the finitely many individual
symbol distances. This gives strict interior and strict exterior
semidecision, not a general exact boundary test.

More generally, for a nonempty subshift presented by a finite
labelled graph on algebraic symbols one can compute both the
infimum of $r$ over it and its Hausdorff distance from $\K$.
Use the finite allowed words of the input for the former.
For either directed distance between two finite graph shifts,
pair edges with labels at most the candidate distance apart,
then project onto the first labels. The question is whether
this projection contains the first shift. It suffices to
compare finite languages of the two graphs after discarding
edges not on bilateral paths: compactness gives a bilateral
match from matches on all centered intervals. Language
inclusion is decidable by retaining, along each path in the
first graph, the subset of possible vertices in the projected
graph, and testing reachability of the empty subset. Use
the grid approximation for the second shift when it is $\K$.
No efficiency claim for real quantifier elimination or graph
size is intended.

\section{A square-root loss on a periodic array}\label{sec:sharp}
We finish Theorem~\ref{thm:main}. The sharp H\"older exponent concerns
$\gamma$, not the horizontal distance, which is Lipschitz.
Take $b=3$, $B=6$, $m=1/20$, $u=1/5$, $w=1/10$, $d=uw$.
Repeat a packet of eight nodes. Within one packet prescribe
the levels up to a common scale and the seven ratios as
\[
 Y=(19/109,1,3,9,27,81,243,26487/19),\qquad
          (0,u,w,\delta,w,u,0).
\]
Between packets set the ratio to zero and the multiplier to
three. Thus all multipliers lie in $J$ and do not depend
on $\delta$. Denote the array by $z^\delta$.
We will show for some $a_*>0$ that
\[
 \gamma(z^0)=m,\qquad
 \gamma(z^\delta)\le m-a_*\sqrt\delta
                  \quad\text{for all sufficiently small }\delta>0 .
\]

\paragraph{Primal fits at the closed cut.}
At $\delta=0$ fit every corner of the relative $m$-box.
For nodes $(1,k,d)$ and three perturbed levels $(A,B',C)$,
the fit $D+M/(s+r)$ is given by
\[
 z_*=\frac{(B'-A)(k-d)}{(C-B')(1-k)},\quad
 r=\frac{z_*-d}{1-z_*},\quad
 M=\frac{(B'-A)(1+r)(k+r)}{1-k},\quad D=A-\frac M{1+r}.
\]
Use $k=u$ on the left triple with nominal levels $(1,3,9)$
and $k=w$ on the right with $(27,81,243)$. Here is the
finite arithmetic, taking the eight independent choices of
factors $19/20,21/20$ on each triple (also replayed in
\texttt{sharp.py}):
\[
\begin{array}{c|cccc}
 &\min r&\max r&\min D&\max(D+M/r)\\ \hline
 \text{left}&13/295&43/545&399/2180&3513/260\\
 \text{right}&1/230&197/11710&420147/23420&26487/20
\end{array}
\]
At a zero cut we may add a nonnegative upward step, by the
binary rows of \eqref{eq:row}. Also a pole on one positive
block extends by zero before the block and by its value
$M/r$ at node scale zero thereafter: take $q=1$ before it
and $q=0$ afterwards. Thus the table suffices. The prefix
level is at most the minimum left constant; the left plateau
is below $14$ and the right constant above $17$; the last
level is at least the maximum right plateau. Use steps for
the nonnegative differences, not a second copy of a plateau.
Between packets the new prefix always exceeds the old terminal
value since $3(1-m)>1+m$. Hence every finite string of packets
admits all corners, by starting at its first perturbed level
and carrying each plateau forward. Convexity and restriction
give $\gamma(z^0)\ge m$.

\paragraph{Moving supporting functional.}
Write $\rho=43/545$, $\xi=1/230$ and put
\[
 L(r)=\frac{(r-\rho)^2}{(r+1)(r+u)(r+d)},\quad
 R(s)=\frac{(s-\xi)^2}{s(s+1)(s+w)(s+d)},\quad Q(s)=sR(s).
\]
By residues of a function with nodes $x_j$ we mean the
coefficients of $1/(r+x_j)$ in its partial fraction expansion,
in the listed order. Form $c$ from $-1$, the three residues
of $L$ at nodes $(1,u,d)$ and the four of $R$ at $(1,w,d,0)$.
Let $G$ have the three residues of $Q$ on the right triple,
$-2$ on the last node of the left triple and zero elsewhere.
For the alternating signs $\epsilon=(+,-,+,-,+,-,+,-)$
write $y(t)=Y(1+t\epsilon)$. Then
\begin{equation}\label{eq:touch}
 \sgn c=-\epsilon,\quad c\cdot y(m)=0,\quad
 G\cdot y(m)=10449/460-2(171/20)>0 .
\end{equation}
Indeed on these corners the left pole is at $\rho$ and its
constant is the first level, while the right pole is at
$\xi$ and its final plateau the last level. The residue sums
for $L,R,Q$ are respectively $1,0,1$ by their behavior at
infinity, and all three vanish as functions at their respective
chosen poles.

For $\delta>0$ put $\tau=d\delta$ and $h=\sqrt\tau$.
We claim the following dual inequality on the packet:
\begin{equation}\label{eq:seam}
               (c-hG/100)\cdot V\ge0\qquad(V\in C).
\end{equation}
Indeed the six middle nodes have scales
$(1,u,d,\tau,\tau w,\tau d)$. For a finite pole at $r>0$
there, extend the samples by zero on the first and $1/r$
on the last node. Put $W=Q(r/\tau)/\tau$. Then the pairings
with $c,G$ are respectively
\[
            L(r)+(\tau/r)W,\qquad W-2/(r+d).
\]
Here $0\le W\le1/r$ since $s(s-\xi)^2\le(s+1)(s+w)(s+d)$
by coefficients. For $r\ge d$ the second pairing is nonpositive.
For $r\le h$ use $\tau/r\ge h$. In the remaining region
$h\le r\le d$ use $hW\le1$ and $L(r)\ge1/100$:
the numerator is at least $1/400$ and the denominator at most
$1/4$. These prove \eqref{eq:seam} on such poles.
The other generators have either only a terminal value (the
last coefficient of $c$ is positive), or constant middle and
last values with a first value between zero and that constant.
Then $c$ pairs nonnegatively and $G$ nonpositively. These
cases exhaust \eqref{eq:row} by the two outer zero cuts.

Since the cones admit approximation along every sequence of
positive middle cuts tending to zero with fixed outer zeros,
$c$ is dual also at $\delta=0$. To see this approximation
directly, first approximate a row at zero by fully positive
ratios with the middle cut fixed to each prescribed $\delta$
and outer ratios tending to zero. Equivalently, for each
fixed $\delta$ choose the outer approximations so close to zero
that the direction sets differ from those at $(0,u,w,\delta,w,u,0)$
by less than $\delta$, using Lemma~\ref{lem:cone}, and then
apply the same lemma at the limit. Thus \eqref{eq:touch} gives
the matching upper bound at zero. For small $h>0$ the
functional in \eqref{eq:seam} keeps all signs of $c$, and on
$y(m)$ it is negative by a fixed multiple of $h$. Hence its
dual quotient in \eqref{eq:corner} is
\[
     m-\frac{h\,G\cdot y(m)}
               {100\sum_i |c_i-hG_i/100|Y_i}.
\]
The packet bounds the bilateral margin from above. This proves
the assertion since $\|z^\delta-z^0\|_\infty=\delta$.

\paragraph{Optimality of the quadratic bound.}
Now use $b=2$, $B=6$ and let $m$ decrease to zero, keeping
$u,w,d$ fixed. Define $\rho,\xi$ by the same triple fits on
the left $(-,+,-)$ and right $(+,-,+)$ corners, respectively.
Use as first nominal level the left constant on that corner
divided by $1+m$ and as last nominal level the right plateau
on its corner divided by $1-m$. At $m=0$ the two triples give
\[
\begin{aligned}
 (r,D,D+M/r)_{\rm left}&=(11/185,13/37,131/11),\\
 (r,D,D+M/r)_{\rm right}&=(13/1310,2673/131,8991/13).
\end{aligned}
\]
Both end multipliers tend to $37/13$. For small $m>0$,
all fits remain positive, and the plateau separation between
triples persists by continuity.

The designated corners still minimize the left constant and
maximize the right plateau. Indeed for \emph{each} left fit
take the residues of $L$ with $\rho$ replaced by that fit's
pole. Their pairing with its triple is its constant; on the
designated triple it is at least the designated constant by
positivity of the kernel. The signs $(+,-,+)$ make this
designated triple the minimizing corner for that pairing.
Likewise take $R$ with $\xi$ replaced by the pole of each
right fit. Its first three residues have signs $(-,+,-)$,
so their pairing is minimized on the designated right triple.
Appending the designated plateau there gives nonnegative
pairing by positivity of the kernel and zero sum of residues.
The last residue is positive, and pairing the given fit with
its own plateau gives zero; hence its plateau is at most the
designated one.

The proof of \eqref{eq:seam} still works with a fixed positive
constant in place of $1/100$: $\rho$ stays separated from
$[0,d]$, and $sQ(s)\le1$ persists by the strict coefficient
bounds on the difference after clearing denominators.
Write this constant as $\kappa$. The pairing $G\cdot y(m)$
tends to $2673/131-18>0$, and all residue vectors stay bounded.
Thus $\gamma(z^0)=m$ as before, while
\[
 (c-\kappa hG)\cdot Y
    =m\sum_i |c_i|Y_i-\kappa h\,G\cdot Y<0
\]
for $h=K m$ with a sufficiently large \emph{fixed} $K$ and
all sufficiently small $m$. This violates nominal feasibility
at $\delta=K^2m^2/d$. Comparing arrays at the same multipliers
for each $m$ proves $r(z^0)=O(m^2)$. The lower bound in
Theorem~\ref{thm:main} gives the other direction. In particular
small horizontal radii here do not reflect a small alphabet
or a growing period.

\section{The stability radius of rounded interpolation}
Here is an application where the difference between an
infimum and an effective length bound matters. For a one-sided
input $z\in(J\times(0,1])^{\mathbb N}$ take the hypotheses
of \cite[Sections 1 and 4]{ER}. In brief, the clock is
\[
 G(d)=P+\int_{[0,h]}\left\lceil\frac h{d+y}\right\rceil
                   d\sigma(y),\qquad
 d_i=\inf\{d>0:G(d)\le Y_i\},
\]
where $h>0$, $P\ge0$ and $\sigma$ has mass
$0<w<\min(1-P,b-1)$, full support, no atom at $h$ and
divergent inverse first moment. Eventual realization asks
that $u_i=d_{i+1}/d_i$ for all sufficiently large $i$ for
one such measure. One may also require a positive smooth
density on $(0,h)$ matching a fixed positive smooth reference
of mass $w$ outside a prescribed initial interval $[0,r_0)$,
$0<r_0<h$, with finitely many specified bounded Borel
integrals retained from that reference.

\begin{corollary}\label{cor:tail}
Write $R$ for the distance to failure of eventual realization
in the positive one-sided input space, either with or without
these extra constraints. With $C$ as in Theorem~\ref{thm:main},
\[
 0\le\liminf_{j\to\infty}
      \sm(z_{[j,j+L)},\A^L\setminus\LL_L)-R(z)\le C/L.
\]
The same holds for the distance to failure of asymptotic
realization (ratio errors tending to zero without the extra
constraints). For eventually periodic algebraic input and
algebraic $b,B$ these radii are computable.
\end{corollary}
\begin{proof}
By \cite[Theorem 4.1]{ER} each radius equals
$\inf_{x\in\omega(z)}r(x)$, where $\omega(z)$ comprises the
bilateral product limits of translates going out the tail.
For a fixed $L$ the displayed liminf equals
$\inf_{x\in\omega(z)}r_L(x)$ by compactness, continuity of
the finite word distance and shift invariance of $\omega(z)$.
Apply the uniform bound. In the periodic tail only finitely
many phases need testing.
\end{proof}
This does not give a finite stopping rule for the liminf of
an arbitrary sequence or identify exact realizability at
radius zero.

\paragraph{Verification scope.}
Lean checks finite rational cores of compact pole propagation,
corner separation in dual coordinates, terminal mass accounting,
discounted sums and the three-region bound. Exact programs
check specified cone examples, transport, cancellation and the
periodic obstruction. They do not formalize real separation,
the limiting arguments, general analytic inversion, algorithms
over the reals or the imported rounded interpolation theorem.

\paragraph{Provenance and reproducibility.}
The mathematical arguments and text were generated primarily
by AI and checked by separate AI reviews. This is not human
peer review. The \href{https://github.com/JA20261201/MATH/tree/67bb920e8da35ee5a012d284cec676e4f9c7b0a3/publications/2027-01-03/groups/MarginCertificates}{versioned verification package}
includes the underlying research draft, Lean sources, a
manifest, replay instructions and four Python checks. It
covers selected proof components and examples, not the entire
paper. The mathematical text is unchanged from that draft.

\noindent\small References \cite{ER,UI,RS,WS} are companion research manuscripts, not peer-reviewed publications.
\end{document}